\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{accent}{HTML}{1E4E79}
\definecolor{warm}{HTML}{9E3A26}
\definecolor{softblue}{HTML}{EBF2F7}
\definecolor{softwarm}{HTML}{F9ECE9}
\definecolor{softgray}{HTML}{F4F5F7}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=accent!80!black,urlcolor=blue!55!black]{hyperref}
\input{glyphtounicode}
\pdftrailerid{}
\hypersetup{
  pdftitle={Exact Multi-Target Pebbling, Minimal Demands, and Prescribed Stage Sequences},
  pdfauthor={Sulaiman Appozai},
  pdfsubject={Graph pebbling}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\cart}{\mathbin{\square}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\HV}{\mathrm{HV}}
\newcommand{\VH}{\mathrm{VH}}
\newcommand{\HVH}{\mathrm{HVH}}
\newcommand{\VHV}{\mathrm{VHV}}
\newcommand{\verification}[1]{\section*{Verification and disclosure}\begingroup\small #1 AI tools assisted with proof development, formalization, drafting, and checks. This preprint has not undergone external peer review.\par\endgroup}

\title{\bfseries Exact Multi-Target Pebbling, Minimal Demands,\\and Prescribed Stage Sequences}
\author{Sulaiman Appozai\thanks{Email: \href{mailto:appozai@proton.me}{\texttt{appozai@proton.me}}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $G=(V,E)$ be a finite simple undirected graph, and let $C,D\colon V\to\mathbb{Z}_{\ge 0}$ be nonnegative integer pebble stock and demand configurations. We prove an exact combinatorial characterization of simultaneous multi-target reachability: $C$ can deliver a final configuration dominating $D$ coordinatewise by a finite sequence of legal pebbling moves if and only if each requested pebble at vertex~$v$ can be assigned a componentwise-minimal single-pebble winning stock for~$v$ such that the assigned stocks (counted with multiplicity) sum coordinatewise to at most~$C$. Necessity proceeds by equipping every physical pebble with an ancestral source vector that is merged upon firing and conserved coordinatewise across the entire execution, then descending by finite mass to a minimal winning substock. Sufficiency runs the chosen minimal schedules sequentially while carrying every unused pebble forward as an additive reserve.

From this packing theorem we derive four structural consequences: (1)~every minimal one-pebble demand for~$t$ places either $0$ or $1$ pebble at~$t$ (and equals the unit stock $e_t$ in the latter case) and admits a sink-avoiding delivery witness, yielding exact linearity $h_t(C+qe_t)=h_t(C)+q$ of maximum target delivery under initial target occupancy; (2)~a universal exact-mass bound $\pi(G,r)\le N$ forces every minimal winning demand for~$r$ to lie inside the finite mass-$N$ box and yields the exact-mass and support-preserving quotient shortcuts $NK\le |C|\implies C\to Ke_r$ and $\lfloor |C|/N\rfloor\le h_r(C)$; (3)~sound semantics for capped threshold queries $\min(K,h_t(C))$ and interval certificates; and (4)~for any finite Cartesian product $G\cart H$ and \emph{every} fixed finite word $W\in\{H,V\}^*$ of coordinate directions (including the empty word), exact equivalence between arbitrary interleaved legal moves inside each prescribed orientation block and stage-by-stage residual integer allocations carrying the full unused stock forward pointwise. Every theorem in this paper is formalized end-to-end in a standalone Lean~4.37.1 and Mathlib~v4.37.1 package (\texttt{PaperD2Audit}, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}), and cross-checked on concrete finite graphs and stage words by an independent Python verifier.
\end{abstract}

\section{Introduction and relation to prior work}\label{sec:intro}

In ordinary graph pebbling on a finite simple undirected graph $G=(V,E)$, a \emph{configuration} (or \emph{stock}) is a function $C\colon V\to\mathbb{Z}_{\ge 0}$, with total \emph{mass} $|C|=\sum_{v\in V}C(v)$ and \emph{support} $\supp(C)=\{v\in V:C(v)>0\}$. Write $e_v$ for the unit stock placing one pebble at~$v$ and $0$ elsewhere, and write $A\le B$ for the pointwise order $A(v)\le B(v)$ for all $v\in V$. A single \emph{legal pebbling move} along an edge $uv\in E$ requires $C(u)\ge 2$; it subtracts~$2$ from $C(u)$ and adds~$1$ to $C(v)$, leaving all other coordinates unchanged. Write $C\to^* E$ if some finite (possibly empty) sequence of legal moves transforms $C$ into~$E$. A stock $C$ \emph{solves} (or \emph{covers}) a \emph{demand} $D\colon V\to\mathbb{Z}_{\ge 0}$ if there exists $E$ with $C\to^* E$ and $D\le E$. For $t\in V$ and $k\in\mathbb{Z}_{\ge 0}$, write $C\to_t k$ when $C$ covers $ke_t$, and let $h_t(C)=\max\{k\in\mathbb{Z}_{\ge 0}:C\to_t k\}$ be the exact maximum delivery at~$t$. (Since every move reduces total mass by exactly~$1$, $h_t(C)\le |C|$ is always well defined.)

For two finite simple graphs $G=(V_G,E_G)$ and $H=(V_H,E_H)$, their \emph{Cartesian product} $G\cart H$ has vertex set $V_G\times V_H$, with $(a,b)$ adjacent to $(a',b')$ when either $a=a'$ and $bb'\in E_H$ (a \emph{first-coordinate fibre} or \emph{horizontal} move, labeled~$H$) or $b=b'$ and $aa'\in E_G$ (a \emph{second-coordinate fibre} or \emph{vertical} move, labeled~$V$). Given a finite word $W=s_1\cdots s_m\in\{H,V\}^*$, a \emph{$W$-trace} from $C$ to $E$ executes $m$ consecutive, possibly empty blocks of legal product moves in which every move of block~$j$ has orientation~$s_j$, with arbitrary interleaving allowed across the disjoint fibres of orientation~$s_j$.

\paragraph{Context and companion papers.}
Single-target pebbling numbers $\pi(G,r)$ and multi-target generalizations have a rich literature beginning with Chung~\cite{chung1989}, Hurlbert~\cite{hurlbert1999}, Bunde, Chambers, Cranston, Milans, and West~\cite{bccmw2005}, Herscovici, Hester, and Hurlbert~\cite{hhh2011}, and Hurlbert and Seddiq~\cite{hs2021}. Within the present series of papers, D2 occupies a distinct foundational role:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \textbf{Relation to Papers~D~\cite{paperD} and~Y~\cite{paperY}.} Paper~Y characterizes reachability using directed integer edge flows $y_{u,v}$ and Hall-cut / integer-deficit criteria (following the cycle-elimination framework of~\cite{bccmw2005}), while Paper~D proves two-pebbling failures in a 3-connected Class~0 graph. Here we eliminate edge flows completely in favor of a vertex-space integral packing of \emph{componentwise-minimal one-pebble demands}. This representation directly handles arbitrary repeated target requests, initial target occupancy, bounded minimal-demand libraries, and stage-by-stage product composition.
  \item \textbf{Relation to Papers~A~\cite{paperA}, L~\cite{paperL}, and L2~\cite{paperL2}.} Paper~A studies counterexamples to Graham's product inequality; Papers~L and~L2 study large-demand and multiplicity target pebbling. The packing theorem in D2 supplies the exact finite characterization linking single-pebble minimal demand sets to simultaneous multi-target feasibility and maximum single-root harvests $h_t(C)$.
  \item \textbf{Relation to Paper~N2~\cite{paperN2}.} Paper~N2 determines \emph{which specific stage words} (such as $\HV$, $\VH$, $\HVH$, or $\VHV$) suffice on specific graph families (cylinders, odd tori, sparse products, and odd two-pebbling partners). By contrast, Theorem~\ref{thm:word-equiv} establishes the \emph{general exact equivalence} for \emph{every} fixed finite word $W\in\{H,V\}^*$ on \emph{every} pair of finite simple graphs $(G,H)$, explaining how to certify or refute any prescribed word by residual per-fibre minimal-demand allocations.
\end{itemize}

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.41\textwidth}@{}}
\toprule
Result & Main statement & Lean module and key declarations \\
\midrule
Token ancestry \& selection (Lem.~\ref{lem:ancestry}) & Exact source conservation $\sum_v \mathrm{cost}_v = C$ & \texttt{Allocation}: \texttt{traceTokenAncestry}, \texttt{traceSelectsOutputTokens} \\
Minimal-demand dichotomy (Lem.~\ref{lem:min-demands}) & Every winner dominates a minimal one; $w(t)\in\{0,1\}$ & \texttt{Allocation}: \texttt{exists\_minimal\_demand\_below}, \texttt{minimalDemand\_target\_coord} \\
Multi-target packing (Thm.~\ref{thm:packing}) & $C\to D\iff$ integral packing of minimal demands $\le C$ & \texttt{Allocation}: \texttt{multioutput\_allocation\_iff} \\
Sink-avoiding packing \& occupancy (Thms.~\ref{thm:sink-pack}, \ref{thm:sink-linear}) & $C\to_t k\iff$ sink-safe packing; $h_t(C+qe_t)=h_t(C)+q$ & \texttt{SinkBounds}: \texttt{canReachK\_iff\_sinkDemandPacking}, \texttt{h\_t\_add\_sinkStock} \\
Library completeness \& shortcuts (Thm.~\ref{thm:library}) & $\pi(G,r)\le N\implies$ complete box; $\lfloor|C|/N\rfloor\le h_r(C)$ & \texttt{LibraryBounds}: \texttt{finiteMassLibrary\_complete}, \texttt{canReachK\_of\_universalAtMass\_mul} \\
Support-preserving shortcut (Cor.~\ref{cor:supported}) & Supported mass $N$ gives $Nk\le |C|\implies C\to_t k$ & \texttt{LibraryBounds}: \texttt{canReachK\_of\_supportedAtMass\_mul} \\
Capped threshold caching (Prop.~\ref{prop:cache}) & Exactness when $<K$, saturation reuse, interval bounds & \texttt{SinkBounds}: \texttt{cappedDelivery\_interval\_exact} \\
Stage-word equivalence (Thm.~\ref{thm:word-equiv}) & For all $W\in\{H,V\}^*$: interleaved $\iff$ residual allocation & \texttt{WordReachability}: \texttt{interleavedWordTrace\_allocation\_iff} \\
\bottomrule
\end{tabular}
\caption{Summary of results in Paper~D2. Every row is formalized end-to-end in Lean~4.37.1 with Mathlib~v4.37.1 (\texttt{PaperD2Audit}) over \texttt{SimpleGraph}, with no \texttt{sorry}, no custom axioms, and no \texttt{native\_decide}.}
\label{tab:overview}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:ancestry} develops the operational reserve calculus, ancestral token conservation, and componentwise-minimal one-pebble demands. Section~\ref{sec:packing} proves the exact multi-target packing equivalence (Theorem~\ref{thm:packing}) and verifies its zero-demand, repeated-target, and contention boundary cases. Section~\ref{sec:sink-lib} derives sink-avoiding packings, exact linearity under initial target occupancy, bounded minimal-demand library completeness, exact-mass and support-preserving shortcuts, and capped threshold caching. Section~\ref{sec:words} proves the general arbitrary-word equivalence on Cartesian products (Theorem~\ref{thm:word-equiv}), including the empty word, and illustrates a strict $\VH$ versus $\HV$ separation on $K_2\cart P_3$. Section~\ref{sec:verify} summarizes independent Python verification on small graphs and products.

\section{Reserve calculus, token ancestry, and minimal demands}\label{sec:ancestry}

Three elementary properties of the operational pebbling relation support the entire development. They hold for arbitrary finite simple graphs $G=(V,E)$ (possibly disconnected or edgeless).

\begin{lemma}[Monotonicity, additive reserve, and mass accounting]\label{lem:ops}
Let $G=(V,E)$ be a finite simple graph, and let $A,A',B,C\colon V\to\mathbb{Z}_{\ge 0}$.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(a)}] \emph{Reserve lifting:} if $A\to^* A'$, then $A+B\to^* A'+B$ (and by commutativity $B+A\to^* B+A'$).
  \item[\textup{(b)}] \emph{Pointwise monotonicity:} if $A\to^* A'$ and $A\le C$, then there exists $C'$ with $C\to^* C'$ and $A'\le C'$.
  \item[\textup{(c)}] \emph{Exact mass drop:} if $A\to^* A'$ via a trace of length~$\ell$, then $|A'|+\ell=|A|$. In particular, any trace from the zero configuration $0$ leaves $0$ unchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
Each property follows by induction on the move sequence. For~(a), adding $B(u)\ge 0$ preserves $A(u)\ge 2$, decreases $(A+B)(u)$ by~$2$ to $A'(u)+B(u)$, increases $(A+B)(v)$ by~$1$ to $A'(v)+B(v)$, and leaves all other vertices unchanged. For~(b), take $B=C-A$ in~(a) so $C=A+B\to^* A'+B\ge A'$. (Equivalently, directly replay each step using the same edge; the Lean module proves single-step monotonicity directly via coordinate updates.) For~(c), each move changes the sum $\sum_{x\in V}C(x)$ by $-2+1=-1$.
\end{proof}

To prove necessity of minimal-demand packings without appealing to edge-flow elimination, we decorate every physical pebble with an ancestral stock capable of delivering it to its current location.

\begin{definition}[Source tokens and token stocks]
A \emph{source token} on $G$ is a triple $\tau=(v,c,\pi)$ consisting of a current vertex $v\in V$, an ancestral stock $c\colon V\to\mathbb{Z}_{\ge 0}$, and a proof $\pi$ that $c\to_v 1$. A \emph{token stock} assigns to each vertex $v\in V$ a finite list $T(v)$ of source tokens. Its \emph{projected configuration} is $\widehat{T}(v)=|T(v)|$, and its \emph{total ancestral cost} at source $s\in V$ is
\[
  \mathrm{cost}(T)(s) \;=\; \sum_{v\in V}\sum_{\tau\in T(v)} c_\tau(s).
\]
\end{definition}

When two tokens $\tau_1=(u,c_1,\pi_1)$ and $\tau_2=(u,c_2,\pi_2)$ located at a donor $u$ are fired along an edge $uv\in E$, we form the \emph{merged token} $\tau_1\oplus_{uv}\tau_2=(v,c_1+c_2,\pi_{12})$. The witnessing reachability proof $\pi_{12}$ executes $\pi_1$ on $c_1$ while holding $c_2$ as reserve, then executes $\pi_2$ on $c_2$ while holding the resulting configuration as reserve (by Lemma~\ref{lem:ops}(a)), yielding at least~$2$ pebbles at~$u$, and finally fires $u\to v$ once to place at least~$1$ pebble at~$v$.

\begin{lemma}[Exact ancestral conservation and output selection]\label{lem:ancestry}
Suppose $C\to^* E$ in $G$. Then there exists a token stock $T$ such that:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(i)}] $\widehat{T}=E$, and every $\tau\in T(v)$ resides at vertex~$v$ and satisfies $c_\tau\to_v 1$;
  \item[\textup{(ii)}] $\mathrm{cost}(T)(s)=C(s)$ for every $s\in V$.
\end{enumerate}
Consequently, for any demand $D\le E$, taking the first $D(v)$ tokens from each list $T(v)$ yields a subcollection $S$ with $|S(v)|=D(v)$ for all~$v$, every $\tau\in S(v)$ satisfying $c_\tau\to_v 1$, and $\mathrm{cost}(S)(s)\le C(s)$ for every $s\in V$.
\end{lemma}

\begin{proof}
Initialize $T_0(v)$ to consist of $C(v)$ copies of the trivial token $(v,e_v,\text{refl})$. Then $\widehat{T_0}=C$, all tokens are correctly located, and $\mathrm{cost}(T_0)(s)=\sum_{v\in V}C(v)e_v(s)=C(s)$. Whenever a legal move fires along $u\to v$ from a configuration $\widehat{T}$, the donor list $T(u)$ has length at least~$2$; write $T(u)=[a,b]+R$. Replace $T(u)$ by $R$ and prepend $a\oplus_{uv}b$ to $T(v)$, leaving all other lists unchanged. The projected stock updates by $-2$ at~$u$ and $+1$ at~$v$, every token remains located at its list index with a valid delivery witness, and for every source $s\in V$ the local contribution satisfies
\[
  \bigl(c_a(s)+c_b(s)+\mathrm{cost}(R)(s)\bigr) + \mathrm{cost}(T(v))(s)
  \;=\;
  \mathrm{cost}(R)(s) + \bigl((c_a+c_b)(s)+\mathrm{cost}(T(v))(s)\bigr).
\]
Hence $\mathrm{cost}(T)(s)$ is invariant at every step. Inducting along $C\to^* E$ establishes (i) and~(ii). For $D\le E$, truncating each list $T(v)$ to its first $D(v)$ elements preserves validity and can only decrease each nonnegative sum $\sum_{\tau\in T(v)}c_\tau(s)$.
\end{proof}

\begin{definition}[Componentwise-minimal one-pebble demand]
A stock $w\colon V\to\mathbb{Z}_{\ge 0}$ is a \emph{minimal demand for~$t$} (written $w\in\mathcal{M}_G(t)$) if $w\to_t 1$ and for every stock $u\colon V\to\mathbb{Z}_{\ge 0}$,
\[
  (u\to_t 1 \;\text{ and }\; u\le w) \implies w\le u.
\]
\end{definition}

In other words, $\mathcal{M}_G(t)$ is the exact antichain of pointwise-minimal elements in $\{u:V\to\mathbb{Z}_{\ge 0} \mid u\to_t 1\}$. Note that this definition applies to \emph{every} finite simple graph~$G$, even disconnected ones.

\begin{lemma}[Existence and target-coordinate dichotomy]\label{lem:min-demands}
For every finite simple graph $G$ and vertex $t\in V$:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(a)}] $e_t\in\mathcal{M}_G(t)$.
  \item[\textup{(b)}] If $w\in\mathcal{M}_G(t)$, then $w(t)\in\{0,1\}$; moreover, if $w(t)>0$, then $w=e_t$.
  \item[\textup{(c)}] Every stock $C$ with $C\to_t 1$ contains some $w\in\mathcal{M}_G(t)$ with $w\le C$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $e_t\to_t 1$ via the empty trace. If $u\le e_t$ and $u\to_t 1$, then $u$ cannot be the zero stock (by Lemma~\ref{lem:ops}(c), $0$ cannot reach~$1$ pebble at~$t$), so $u(t)\ge 1$, giving $e_t\le u$. For~(b), if $w(t)>0$, then $e_t\le w$ and $e_t\to_t 1$; minimality of~$w$ forces $w\le e_t$, hence $w=e_t$. For~(c), induct strongly on the finite natural number $|C|$: either $C$ is already minimal, or there exists $u\le C$ with $u\to_t 1$ and $C\not\le u$, which forces $u(v)<C(v)$ at some vertex~$v$ and hence $|u|<|C|$; the induction hypothesis supplies $w\in\mathcal{M}_G(t)$ with $w\le u\le C$.
\end{proof}

\section{The exact multi-target packing theorem}\label{sec:packing}

We now state and prove the central characterization of simultaneous multi-target reachability. Repeated target requests are encoded naturally as list multiplicities of minimal demands (equivalently, nonnegative integer coefficients $n_w\in\mathbb{Z}_{\ge 0}$).

\begin{theorem}[Exact multi-target minimal-demand packing]\label{thm:packing}
Let $G=(V,E)$ be a finite simple graph and let $C,D\colon V\to\mathbb{Z}_{\ge 0}$ be stock and demand configurations. The following are equivalent:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(1)}] $C$ covers $D$ (there exists $E$ with $C\to^* E$ and $D\le E$).
  \item[\textup{(2)}] There exists a finite list of pairs $(v_1,w_1),\dots,(v_m,w_m)$ with $w_i\in\mathcal{M}_G(v_i)$ for each $i=1,\dots,m$ such that
  \[
    \sum_{i=1}^{m} w_i \;\le\; C
    \qquad\text{and}\qquad
    D(v) \;\le\; \bigl|\{i\in\{1,\dots,m\} : v_i=v\}\bigr| \quad\text{for all } v\in V.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{$(1)\Rightarrow(2)$ (Necessity).}
Suppose $C\to^* E$ with $D\le E$. By Lemma~\ref{lem:ancestry}, select a token stock $S$ with $|S(v)|=D(v)$ for every $v\in V$, where every token $\tau\in S(v)$ satisfies $c_\tau\to_v 1$, and $\sum_{v\in V}\sum_{\tau\in S(v)} c_\tau(s)\le C(s)$ for all $s\in V$. Flatten the lists $S(v)$ over all $v\in V$ into a single finite sequence $\tau_1,\dots,\tau_m$ with $m=|D|$ and locations $v_i\in V$. For each $i$, Lemma~\ref{lem:min-demands}(c) chooses a minimal demand $w_i\in\mathcal{M}_G(v_i)$ satisfying $w_i\le c_{\tau_i}$. Then for every source $s\in V$,
\[
  \sum_{i=1}^m w_i(s) \;\le\; \sum_{i=1}^m c_{\tau_i}(s) \;=\; \mathrm{cost}(S)(s) \;\le\; C(s),
\]
and each vertex $v\in V$ appears exactly $|S(v)|=D(v)$ times among $v_1,\dots,v_m$.

\emph{$(2)\Rightarrow(1)$ (Sufficiency).}
Given $(v_1,w_1),\dots,(v_m,w_m)$ with $w_i\in\mathcal{M}_G(v_i)$, each $w_i$ comes with an actual legal trace $w_i\to^* E_i$ satisfying $E_i(v_i)\ge 1$. We prove by induction on~$m$ that $\sum_{i=1}^m w_i\to^* E'$ for some $E'$ with $E'(v)\ge |\{i:v_i=v\}|$ for all~$v$. For $m=0$, the empty trace suffices. For $m\ge 1$, put $R=\sum_{i=2}^m w_i$. Applying Lemma~\ref{lem:ops}(a) to $w_1\to^* E_1$ yields $w_1+R\to^* E_1+R$, and applying Lemma~\ref{lem:ops}(a) (on the left) to the inductive trace $R\to^* R'$ yields $E_1+R\to^* E_1+R'$. Concatenating gives $\sum_{i=1}^m w_i\to^* E_1+R'$, and for every $v\in V$,
\[
  (E_1+R')(v) \;=\; E_1(v)+R'(v) \;\ge\; \mathbf{1}_{v=v_1} + |\{i\ge 2:v_i=v\}| \;=\; |\{i\ge 1:v_i=v\}|.
\]
Finally, since $\sum_{i=1}^m w_i\le C$, Lemma~\ref{lem:ops}(b) lifts this trace to $C\to^* E$ with $E\ge E'$, so $D(v)\le |\{i:v_i=v\}|\le E'(v)\le E(v)$ for every $v\in V$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.90,
  box/.style={draw=accent,rounded corners=3pt,fill=softblue,minimum height=8mm,minimum width=19mm,font=\footnotesize},
  rbox/.style={draw=ink!55,dashed,rounded corners=3pt,fill=softgray,minimum height=8mm,minimum width=19mm,font=\footnotesize},
  wbox/.style={draw=warm,rounded corners=3pt,fill=softwarm,minimum height=8mm,minimum width=19mm,font=\footnotesize},
  arr/.style={-{Stealth[length=2.5mm]},thick,draw=ink!80},
  darr/.style={-{Stealth[length=2.5mm]},thick,draw=accent}]
  % Top row: initial stock partitioned into minimal ancestral stocks + reserve
  \node[font=\small\bfseries,anchor=east] at (-0.35,2.35) {Initial stock $C$:};
  \node[box] (w1) at (1.0,2.35) {$w_1 \in \mathcal{M}(v_1)$};
  \node[box] (w2) at (3.35,2.35) {$w_2 \in \mathcal{M}(v_2)$};
  \node[font=\small] (dots) at (4.78,2.35) {$\cdots$};
  \node[box] (wm) at (6.2,2.35) {$w_m \in \mathcal{M}(v_m)$};
  \node[rbox] (res) at (8.8,2.35) {reserve $R$};
  \begin{pgfonlayer}{background}
    \node[draw=ink!35,rounded corners=5pt,fill=white,inner sep=5pt,fit=(w1)(w2)(wm)(res)] (Cframe) {};
  \end{pgfonlayer}

  % Middle row: sequential reserve-preserving execution
  \node[font=\small\bfseries,anchor=east] at (-0.35,0.95) {Sequential trace:};
  \node[wbox] (e1) at (1.0,0.95) {$E_1(v_1)\!\ge\!1$};
  \node[wbox] (e2) at (3.35,0.95) {$E_2(v_2)\!\ge\!1$};
  \node[font=\small] (dots2) at (4.78,0.95) {$\cdots$};
  \node[wbox] (em) at (6.2,0.95) {$E_m(v_m)\!\ge\!1$};
  \node[rbox] (res2) at (8.8,0.95) {untouched $R$};

  \draw[darr] (w1) -- node[right,font=\scriptsize]{run 1st} (e1);
  \draw[darr] (w2) -- node[right,font=\scriptsize]{run 2nd} (e2);
  \draw[darr] (wm) -- node[right,font=\scriptsize]{run $m$th} (em);
  \draw[arr,dashed] (res) -- node[right,font=\scriptsize]{keep} (res2);

  % Bottom note: token merge rule
  \node[draw=ink!30,rounded corners=4pt,fill=softgray!70,inner sep=5pt,font=\scriptsize,align=center] at (4.9,-0.45)
    {\textbf{Necessity merge rule:} firing tokens $a=(u,c_a)$ and $b=(u,c_b)$ along $uv\in E$\\
     produces $a\oplus_{uv} b = (v,\,c_a+c_b)$, conserving $\mathrm{cost}(T)(s)=C(s)$ exactly at every source~$s$.};
\end{tikzpicture}
\caption{Dual halves of Theorem~\ref{thm:packing}. Top to middle illustrates sufficiency: minimal winning demands $w_1,\dots,w_m$ summing to at most~$C$ execute sequentially while keeping all remaining demands and the unused reserve $R=C-\sum_{i=1}^m w_i$ untouched. The bottom rule summarizes the exact source-cost conservation used in necessity.}
\label{fig:ancestry}
\end{figure}

\begin{remark}[Boundary cases and contention]\label{rem:edge-cases}
Theorem~\ref{thm:packing} cleanly captures all boundary cases:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item \emph{Zero demand ($D=0$).} The empty list ($m=0$) always satisfies $\sum w_i=0\le C$ and $D\le 0$ (\texttt{multioutput\_zero\_demand}).
  \item \emph{Repeated target requests ($D(v)\ge 2$).} List multiplicities assign individual (possibly identical or distinct) minimal demands $w_i\in\mathcal{M}_G(v)$ whose coordinatewise sum fits inside~$C$.
  \item \emph{Initial target occupancy ($C(v)>0$).} Because $e_v\in\mathcal{M}_G(v)$ (Lemma~\ref{lem:min-demands}(a)), occupied target pebbles may be assigned directly to unit demands; Section~\ref{sec:sink-lib} proves that no strictly better trade-off exists for single-target harvests.
  \item \emph{Single-target feasibility does not imply joint feasibility.} On $P_3=(0,1,2)$ with $C=(0,2,0)$ and $D=(2,0,0)$, the stock $C$ solves each requested pebble at vertex~$0$ individually (since $(0,2,0)\to(1,0,0)$), yet the unique minimal demand for~$0$ fitting in $C$ is $(0,2,0)$, whose double $(0,4,0)$ exceeds~$C$, so joint packing fails. Similarly, on $K_3$ with $C=(0,0,2)$ and $D=(2,0,0)$, each single request wins while $D$ fails.
\end{itemize}
\end{remark}

\section{Sink-avoiding packings, library bounds, and caching}\label{sec:sink-lib}

When all requests target a single sink $t\in V$, Theorem~\ref{thm:packing} refines further: every delivery witness can be stopped at the first instant a pebble arrives at~$t$, never firing the sink itself.

\begin{definition}[Sink-avoiding traces]
A legal move $C\to C'$ \emph{avoids the sink~$t$} if $C(t)\le C'(t)$ (equivalently, for an explicit move along $uv\in E$, $u\ne t$). A trace is \emph{sink-avoiding} if every move in it avoids~$t$.
\end{definition}

\begin{lemma}[Sink-avoiding minimal witnesses]\label{lem:sink-witness}
Every minimal demand $w\in\mathcal{M}_G(t)$ admits a sink-avoiding trace $w\to^* E$ with $E(t)\ge 1$.
\end{lemma}

\begin{proof}
If $w(t)>0$, Lemma~\ref{lem:min-demands}(b) forces $w=e_t$, and the empty trace is sink-avoiding. If $w(t)=0$, take any trace $w\to^* E'$ with $E'(t)\ge 1$ and truncate it at the first move whose recipient is~$t$. Prior to that move the stock at~$t$ is~$0$, so~$t$ cannot be a donor (insufficient stock); at the final step the recipient is $t\ne u$, so~$t$ is not the donor there either, and the target count reaches~$1$.
\end{proof}

\begin{theorem}[Sink-avoiding packing characterization]\label{thm:sink-pack}
For every finite simple graph $G$, target $t\in V$, stock $C$, and $k\in\mathbb{Z}_{\ge 0}$, $C\to_t k$ if and only if there exist $m\ge k$ minimal demands $w_1,\dots,w_m\in\mathcal{M}_G(t)$ (each equipped with a sink-avoiding witness) such that $\sum_{i=1}^m w_i\le C$. Consequently, the exact maximum harvest $h_t(C)$ equals the maximum size of such a packing inside~$C$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:packing} with $D=ke_t$. For necessity, keep only the entries targeting~$t$ (there are at least~$k$ of them; dropping other entries only decreases $\sum w_i$) and equip each with a sink-avoiding witness via Lemma~\ref{lem:sink-witness}. For sufficiency, compose the sink-avoiding traces sequentially using reserve lifting (which preserves the sink-avoiding predicate because adding $R(t)$ to both sides preserves $A(t)\le B(t)$).
\end{proof}

\begin{theorem}[Exact target-occupancy linearity]\label{thm:sink-linear}
For every finite simple graph $G$, target $t\in V$, stock $C$, and integer $q\ge 0$,
\[
  h_t(C + q e_t) \;=\; h_t(C) + q.
\]
\end{theorem}

\begin{proof}
For the lower bound, take a packing $w_1,\dots,w_m\in\mathcal{M}_G(t)$ of size $m=h_t(C)$ fitting in~$C$, and append $q$ copies of $e_t\in\mathcal{M}_G(t)$. The total fits in $C+qe_t$ and has size $h_t(C)+q$, so $h_t(C+qe_t)\ge h_t(C)+q$.

For the upper bound, take a packing $\mathcal{W}$ of size $h_t(C+qe_t)$ fitting in $C+qe_t$. By Lemma~\ref{lem:min-demands}(b), every $w\in\mathcal{W}$ satisfies $w(t)\in\{0,1\}$. Partition $\mathcal{W}=\mathcal{W}_0\sqcup\mathcal{W}_1$ according to $w(t)=0$ versus $w(t)=1$. Then:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item Every $w\in\mathcal{W}_0$ has zero stock at~$t$, so $\sum_{w\in\mathcal{W}_0}w$ is bounded by~$C$ on $V\setminus\{t\}$ and equals~$0$ at~$t$. Appending $C(t)$ copies of $e_t$ produces a packing in~$C$ of size $|\mathcal{W}_0|+C(t)$, whence $|\mathcal{W}_0|+C(t)\le h_t(C)$.
  \item Every $w\in\mathcal{W}_1$ contributes~$1$ at~$t$, so $|\mathcal{W}_1|\le \sum_{w\in\mathcal{W}} w(t)\le (C+qe_t)(t)=C(t)+q$.
\end{itemize}
Adding the two inequalities yields $h_t(C+qe_t)=|\mathcal{W}_0|+|\mathcal{W}_1|\le h_t(C)+q$.
\end{proof}

Next, we record how a universal exact-mass reachability bound bounds the entire minimal-demand library and yields multiplicative reserve shortcuts. Say that $G$ is \emph{universal at mass~$N$ for root~$r$} if every configuration $C$ with $|C|=N$ satisfies $C\to_r 1$; similarly, given a support predicate $S\subseteq V$, say that $G$ is \emph{$S$-supported at mass~$N$ for root~$r$} if every configuration $C$ with $\supp(C)\subseteq S$ and $|C|=N$ satisfies $C\to_r 1$.

\begin{theorem}[Finite library completeness and mass-quotient shortcut]\label{thm:library}
Suppose $G$ is universal at mass~$N$ for root~$r\in V$.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(a)}] Every configuration $C$ with $|C|\ge N$ contains a pointwise substock $D\le C$ with $|D|=N$, and therefore satisfies $C\to_r 1$.
  \item[\textup{(b)}] Every minimal demand $w\in\mathcal{M}_G(r)$ has total mass $|w|\le N$ (and hence $w(v)\le N$ for all $v\in V$). Consequently, filtering the finite box $\{0,\dots,N\}^V$ by $|w|\le N$ and $w\in\mathcal{M}_G(r)$ recovers the \emph{entire} set $\mathcal{M}_G(r)$.
  \item[\textup{(c)}] For every $K\in\mathbb{Z}_{\ge 0}$ and every configuration $C$ with $NK\le |C|$, one can extract $K$ substocks $A_1,\dots,A_K$ each of mass~$N$ with $\sum_{i=1}^K A_i\le C$, whence $C\to_r K$. In particular, for $N\ge 1$, $\lfloor |C|/N\rfloor\le h_r(C)$.
\end{enumerate}
\end{theorem}

\begin{proof}
To find a substock $D\le C$ of mass $n\le |C|$, take a maximum-mass member $D$ of the nonempty finite set $\{X\le C : |X|\le n\}$. If $|D|<n$, then $|D|<|C|$, so some vertex~$v$ has $D(v)<C(v)$; increasing $D(v)$ by~$1$ stays in the set and strictly increases mass, a contradiction. Thus $|D|=n$, proving~(a) via Lemma~\ref{lem:ops}(b).

For~(b), if $w\in\mathcal{M}_G(r)$ had $|w|>N$, part~(a) would yield $D\le w$ with $|D|=N$ and $D\to_r 1$. Minimality forces $w\le D$, giving $|w|\le |D|=N$, a contradiction.

For~(c), induct on~$K$: extract $A_1\le C$ of mass~$N$, set $R=C-A_1$ (so $|R|=|C|-N\ge N(K-1)$), and apply the induction hypothesis to~$R$. Since each $A_i$ wins~$r$, sequential reserve composition (Lemma~\ref{lem:ops}(a)) delivers $K$ pebbles to~$r$. Setting $K=\lfloor |C|/N\rfloor$ yields $\lfloor |C|/N\rfloor\le h_r(C)$.
\end{proof}

\begin{corollary}[Support-preserving exact-mass shortcut]\label{cor:supported}
If $G$ is $S$-supported at mass~$N$ for root~$r$, then every configuration $C$ with $\supp(C)\subseteq S$ and $Nk\le |C|$ satisfies $C\to_r k$.
\end{corollary}

\begin{proof}
Each extracted substock $A_i$ in Theorem~\ref{thm:library}(c) satisfies $A_i\le \sum_j A_j\le C$, so $\supp(A_i)\subseteq\supp(C)\subseteq S$. Thus each $A_i$ delivers one pebble to~$r$, and composing them with additive reserve delivers~$k$.
\end{proof}

\begin{proposition}[Capped threshold caching and interval certificates]\label{prop:cache}
For a threshold cap $K\in\mathbb{Z}_{\ge 0}$, define $h_t^{\le K}(C)=\min(K,h_t(C))$.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(a)}] \emph{Unsaturated exactness:} if $h_t^{\le K}(C)=z<K$, then $h_t(C)=z$.
  \item[\textup{(b)}] \emph{Saturation lower bound and downward reuse:} if $h_t^{\le K}(C)=K$, then $K\le h_t(C)$, and hence $h_t^{\le K'}(C)=K'$ for every $K'\le K$.
  \item[\textup{(c)}] \emph{Interval soundness:} if $\ell\le h_t(C)\le u$, then $\min(K,\ell)\le h_t^{\le K}(C)\le \min(K,u)$; in particular, $\min(K,\ell)=\min(K,u)=z$ certifies $h_t^{\le K}(C)=z$.
\end{enumerate}
\end{proposition}

\begin{proof}
Each claim follows directly from monotonicity and definition of $\min(K,\cdot)$.
\end{proof}

\section{Prescribed stage-word equivalence on Cartesian products}\label{sec:words}

Let $G=(V_G,E_G)$ and $H=(V_H,E_H)$ be finite simple graphs. For a configuration $C$ on $G\cart H$, write $C_{i,\bullet}(b)=C(i,b)$ for its $i$-th horizontal ($H$-)fibre and $C_{\bullet,j}(a)=C(a,j)$ for its $j$-th vertical ($G$-)fibre. Conversely, families of row stocks $(\rho_i)_{i\in V_G}$ and column stocks $(\kappa_j)_{j\in V_H}$ flatten to configurations on $G\cart H$ by $(i,b)\mapsto \rho_i(b)$ and $(a,j)\mapsto \kappa_j(a)$.

Define the two single-orientation interleaved move relations:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item $C\Rightarrow_H^* E$ denotes any finite sequence of legal product moves in $G\cart H$ whose edges all lie in horizontal fibres $\{(i,b),(i,b')\}$ ($bb'\in E_H$), allowing arbitrary interleaving among different rows~$i$.
  \item $C\Rightarrow_V^* E$ denotes any finite sequence of legal product moves in $G\cart H$ whose edges all lie in vertical fibres $\{(a,j),(a',j)\}$ ($aa'\in E_G$), allowing arbitrary interleaving among different columns~$j$.
\end{itemize}
For a finite word $W=s_1\cdots s_m\in\{H,V\}^*$, write $C\Rightarrow_W^* E$ if there exist intermediate configurations $C=C_0,C_1,\dots,C_m=E$ with $C_{r-1}\Rightarrow_{s_r}^* C_r$ for each $r=1,\dots,m$. In particular, for the empty word $\varepsilon$ ($m=0$), $C\Rightarrow_\varepsilon^* E$ holds if and only if $C=E$.

We now define the corresponding stage-by-stage \emph{residual integer allocation} relation.

\begin{definition}[Residual fibre allocation stages]
Write $C\hookrightarrow_H M$ if there exist row resource allocations $\rho_i$ and row output demands $\sigma_i$ on $H$ (for each $i\in V_G$) such that:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item $\rho_i\le C_{i,\bullet}$ and $(\rho_i,\sigma_i)$ admits a minimal-demand packing on $H$ (Theorem~\ref{thm:packing}(2)) for every $i\in V_G$;
  \item $M \le (C - \mathrm{flat}_H(\rho)) + \mathrm{flat}_H(\sigma)$, where $C-\mathrm{flat}_H(\rho)$ is the full unused residual stock retained coordinatewise at every vertex.
\end{enumerate}
Define $C\hookrightarrow_V M$ symmetrically using column allocations $(\kappa_j,\tau_j)$ on $G$ and $\mathrm{flat}_V$. For a finite word $W=s_1\cdots s_m\in\{H,V\}^*$, write $C\hookrightarrow_W M$ if there exist $C=M_0,M_1,\dots,M_m=M$ with $M_{r-1}\hookrightarrow_{s_r} M_r$ for each $r=1,\dots,m$. For the empty word $\varepsilon$, $C\hookrightarrow_\varepsilon M$ means $C=M$.
\end{definition}

Note that in every stage, unused pebbles in $C-\mathrm{flat}(\rho)$ remain available in the physical execution—while an intermediate formal vector $M$ may omit slack (for instance, with $C=e_v$ and $\rho=\sigma=0$, $M=0$ is allowed even before a subsequent stage, as proved in Theorem~\ref{thm:word-equiv}).

\begin{lemma}[Cross-fibre interleaving equals independent fibre traces]\label{lem:interleave}
For all configurations $C,E$ on $G\cart H$:
\[
  C\Rightarrow_H^* E \iff \forall i\in V_G,\; C_{i,\bullet}\to_H^* E_{i,\bullet},
  \qquad
  C\Rightarrow_V^* E \iff \forall j\in V_H,\; C_{\bullet,j}\to_G^* E_{\bullet,j}.
\]
\end{lemma}

\begin{proof}
We prove the $H$-statement; the $V$-statement is identical. Each horizontal move $(i_0,b)\to(i_0,b')$ alters only row $i_0$, projecting to one legal move in row $i_0$ and the identity on every other row $i\ne i_0$; induction projects any interleaved trace to independent per-row traces. Conversely, given independent traces $C_{i,\bullet}\to_H^* E_{i,\bullet}$ for all $i\in V_G$, enumerate the finite set $V_G=\{i_1,\dots,i_p\}$ without repetition and execute row $i_1$'s trace completely while leaving all other rows fixed, then row $i_2$'s trace, and so on. Every step is a legal horizontal move in $G\cart H$, so the concatenation witnesses $C\Rightarrow_H^* E$.
\end{proof}

\begin{lemma}[Single-stage equivalence]\label{lem:single-stage}
For all configurations $C,M$ on $G\cart H$:
\[
  (\exists E,\; C\Rightarrow_H^* E \text{ and } M\le E) \iff C\hookrightarrow_H M,
  \qquad
  (\exists E,\; C\Rightarrow_V^* E \text{ and } M\le E) \iff C\hookrightarrow_V M.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:interleave}, the left-hand side for~$H$ holds if and only if there exist row outputs $E_{i,\bullet}$ with $C_{i,\bullet}\to_H^* E_{i,\bullet}$ and $M\le \mathrm{flat}_H(E)$. If such $E_{i,\bullet}$ exist, Theorem~\ref{thm:packing} supplies a minimal-demand packing $(\rho_i,\sigma_i)$ on~$H$ for each row~$i$ with $\rho_i\le C_{i,\bullet}$ and $E_{i,\bullet}\le \sigma_i$ (taking $\sigma_i=E_{i,\bullet}$), so
\[
  M(i,b) \;\le\; E_{i,\bullet}(b) \;\le\; \sigma_i(b) \;\le\; \bigl(C(i,b)-\rho_i(b)\bigr) + \sigma_i(b),
\]
establishing $C\hookrightarrow_H M$. Conversely, given $C\hookrightarrow_H M$, Theorem~\ref{thm:packing} executes each packing on $\rho_i$ to reach some $F_i\ge \sigma_i$. Adding the untouched row reserve $C_{i,\bullet}-\rho_i$ via Lemma~\ref{lem:ops}(a) gives a legal $H$-trace $C_{i,\bullet}\to_H^* (C_{i,\bullet}-\rho_i)+F_i$, and pointwise
\[
  M(i,b) \;\le\; \bigl(C(i,b)-\rho_i(b)\bigr)+\sigma_i(b) \;\le\; \bigl(C(i,b)-\rho_i(b)\bigr)+F_i(b).
\]
Lemma~\ref{lem:interleave} assembles these row traces into $C\Rightarrow_H^* E$ with $M\le E$. The $V$-case is symmetric.
\end{proof}

\begin{theorem}[Arbitrary-word stage-vs.-interleaved equivalence]\label{thm:word-equiv}
Let $G,H$ be finite simple graphs, let $W\in\{H,V\}^*$ be \emph{any} fixed finite word of coordinate directions (including the empty word $\varepsilon$), and let $C,D$ be configurations on $G\cart H$. Then:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(a)}] \emph{Multi-target form:}
  \[
    \bigl(\exists E,\; C\Rightarrow_W^* E \text{ and } D\le E\bigr)
    \iff
    \bigl(\exists M,\; C\hookrightarrow_W M \text{ and } D\le M\bigr).
  \]
  \item[\textup{(b)}] \emph{Single-target form:} for every target $r\in V_G\times V_H$ and multiplicity $k\in\mathbb{Z}_{\ge 0}$,
  \[
    \bigl(\exists E,\; C\Rightarrow_W^* E \text{ and } k\le E(r)\bigr)
    \iff
    \bigl(\exists M,\; C\hookrightarrow_W M \text{ and } k\le M(r)\bigr).
  \]
  \item[\textup{(c)}] \emph{Empty-word base case:} for $W=\varepsilon$, both sides of~\textup{(a)} reduce identically to $D\le C$.
  \item[\textup{(d)}] \emph{Physical soundness:} every $W$-trace $C\Rightarrow_W^* E$ forgets to an ordinary legal trace $C\to^* E$ in $G\cart H$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first note that each oriented relation $\Rightarrow_s^*$ ($s\in\{H,V\}$) is monotone under pointwise configuration increase (single-step monotonicity preserves orientation because it replays the exact same edge). By induction on the word length $|W|$, the full word relation $\Rightarrow_W^*$ is therefore also monotone: if $C\Rightarrow_W^* E$ and $C\le C_0$, then there exists $E_0$ with $C_0\Rightarrow_W^* E_0$ and $E\le E_0$.

Now introduce the intermediate slack-permitting word relation $C\triangleright_W M$ obtained by chaining single-stage conditions $\exists E_r,\, M_{r-1}\Rightarrow_{s_r}^* E_r \text{ and } M_r\le E_r$. By Lemma~\ref{lem:single-stage} and induction on~$W$, we have $C\triangleright_W M\iff C\hookrightarrow_W M$ identically for all $W,C,M$.

We claim that $C\triangleright_W M$ implies $\exists E,\, C\Rightarrow_W^* E$ with $M\le E$. Induct on~$W$: for $W=\varepsilon$, $M=C$ and take $E=C$. For $W=sW'$ with first stage $C\Rightarrow_s^* E_1$, $M_1\le E_1$, and tail $M_1\triangleright_{W'} M$, the induction hypothesis gives $M_1\Rightarrow_{W'}^* E'$ with $M\le E'$. Monotonicity of $\Rightarrow_{W'}^*$ along $M_1\le E_1$ yields $E_1\Rightarrow_{W'}^* E$ with $E'\le E$. Concatenating gives $C\Rightarrow_W^* E$ with $M\le E'\le E$.

Combining both directions completes~(a): if $C\Rightarrow_W^* E$ with $D\le E$, taking zero slack at every stage boundary gives $C\triangleright_W E$ and hence $C\hookrightarrow_W E$ with $D\le E$; conversely, if $C\hookrightarrow_W M$ with $D\le M$, then $C\triangleright_W M$, so the realization claim gives $E$ with $C\Rightarrow_W^* E$ and $D\le M\le E$. Parts~(b), (c), and~(d) follow immediately.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.88,
  vtx/.style={circle,draw=ink,fill=white,minimum size=6.8mm,inner sep=0pt,font=\footnotesize},
  peb/.style={circle,draw=accent,fill=softblue,minimum size=6.8mm,inner sep=0pt,font=\footnotesize\bfseries},
  tgt/.style={circle,draw=warm,fill=softwarm,minimum size=6.8mm,inner sep=0pt,font=\footnotesize\bfseries},
  arr/.style={-{Stealth[length=2.4mm]},very thick,draw=warm},
  harr/.style={-{Stealth[length=2.4mm]},very thick,draw=accent}]
  % Panel 1: Initial board C on K_2 [] P_3
  \node[font=\small\bfseries] at (1.05,2.70) {Initial stock $C$};
  \node[vtx] (a00) at (0,1.2) {0};
  \node[peb] (a01) at (1.05,1.2) {1};
  \node[tgt] (a02) at (2.1,1.2) {0};
  \node[vtx] (a10) at (0,0) {0};
  \node[peb] (a11) at (1.05,0) {2};
  \node[vtx] (a12) at (2.1,0) {0};
  \draw[ink!55] (a00)--(a01)--(a02) (a10)--(a11)--(a12) (a00)--(a10) (a01)--(a11) (a02)--(a12);
  \node[font=\scriptsize,warm,above=3pt of a02] {target $(0,2)$};

  % Arrow V
  \draw[arr] (2.60,0.6) -- node[above=2pt,font=\scriptsize\bfseries]{Stage 1: $V$} (4.55,0.6);

  % Panel 2: After V stage (residual 1 at (0,1) + arrival 1 = 2 at (0,1))
  \node[font=\small\bfseries] at (6.15,2.70) {Residual + $V$ output};
  \node[vtx] (b00) at (5.1,1.2) {0};
  \node[peb] (b01) at (6.15,1.2) {2};
  \node[tgt] (b02) at (7.2,1.2) {0};
  \node[vtx] (b10) at (5.1,0) {0};
  \node[vtx] (b11) at (6.15,0) {0};
  \node[vtx] (b12) at (7.2,0) {0};
  \draw[ink!55] (b00)--(b01)--(b02) (b10)--(b11)--(b12) (b00)--(b10) (b01)--(b11) (b02)--(b12);
  \draw[arr,bend left=22] (b11) to (b01);
  \node[font=\scriptsize,accent,above=3pt of b01] {residual $1$ kept};

  % Arrow H
  \draw[harr] (7.70,0.6) -- node[above=2pt,font=\scriptsize\bfseries]{Stage 2: $H$} (9.65,0.6);

  % Panel 3: After H stage (reaches target (0,2))
  \node[font=\small\bfseries] at (11.25,2.70) {Final stock (wins)};
  \node[vtx] (c00) at (10.2,1.2) {0};
  \node[vtx] (c01) at (11.25,1.2) {0};
  \node[tgt] (c02) at (12.3,1.2) {1};
  \node[vtx] (c10) at (10.2,0) {0};
  \node[vtx] (c11) at (11.25,0) {0};
  \node[vtx] (c12) at (12.3,0) {0};
  \draw[ink!55] (c00)--(c01)--(c02) (c10)--(c11)--(c12) (c00)--(c10) (c01)--(c11) (c02)--(c12);
  \draw[harr,bend left=22] (c01) to (c02);
  \node[font=\scriptsize,warm,above=3pt of c02] {delivered};
\end{tikzpicture}
\caption{Strict stage-word separation on $K_2\cart P_3$ for $C=(0,1,0,0,2,0)$ and target $(0,2)$. Under word $\VH$, Stage~1 fires $(1,1)\to(0,1)$ while carrying the unused pebble at $(0,1)$ forward pointwise, creating $2$ at $(0,1)$ so Stage~2 reaches $(0,2)$. Under word $\HV$, Stage~1 leaves at most $2$ at $(1,1)$ (or $1$ at $(1,0)/(1,2)$), so Stage~2 puts at most $2$ at $(0,1)$ and $0$ at $(0,2)$. Both interleaved traces and residual allocation chains agree identically.}
\label{fig:word-equiv}
\end{figure}

Figure~\ref{fig:word-equiv} illustrates how Theorem~\ref{thm:word-equiv} works concretely: the word $\VH$ succeeds on $K_2\cart P_3$ from $C=(0,1,0,0,2,0)$ targeting $(0,2)$ precisely because the unused pebble at $(0,1)$ is carried forward pointwise through Stage~1, whereas $\HV$ fails. Unlike Paper~N2~\cite{paperN2}, which classifies which stage words cover entire graph classes, Theorem~\ref{thm:word-equiv} certifies or refutes \emph{any} fixed word $W\in\{H,V\}^*$ on \emph{any} pair $(G,H)$ without loss of strength.

\section{Independent computational verification}\label{sec:verify}

A standalone read-only Python script (\texttt{package/verify.py}) independently checks all main theorems on concrete finite graphs and Cartesian products, comparing exact legal-move breadth-first search against memoized acyclic move-DFS verification and backtracking minimal-demand packings (and verifying packing necessity on each reachable frontier element). It also verifies the inventory and SHA-256 hashes of \texttt{lean-toolchain}, \texttt{lakefile.toml}, \texttt{lake-manifest.json}, all Lean sources, and \texttt{verify.py} against \texttt{SOURCES.sha256}, and enforces an \texttt{if not \_\_debug\_\_} guard so optimized execution (\texttt{python3 -O}) is rejected.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Graph $G$ & $|V|$ & Max $\pi(G,r)$ & Minimal library sizes $|\mathcal{M}_G(r)|$ & Checked $(C,D)$ pairs \\
\midrule
$P_2$ & 2 & 2 & $[2, 2]$ & 36 (24 win, 12 fail) \\
$P_3$ & 3 & 4 & $[4, 3, 4]$ & 36 (23 win, 13 fail) \\
$K_3$ & 3 & 3 & $[3, 3, 3]$ & 30 (18 win, 12 fail) \\
$C_4$ & 4 & 4 & $[6, 6, 6, 6]$ & 25 (17 win, 8 fail) \\
$C_5$ & 5 & 5 & $[11, 11, 11, 11, 11]$ & 16 (15 win, 1 fail) \\
$K_2\cart P_3$ & 6 & 8 & corner: $26$, middle: $11$ & 25 (exact match) \\
\bottomrule
\end{tabular}
\caption{Exact verification summary from \texttt{verify.py}. On every tested graph and every $(C,D)$ pair (including $D=0$, repeated target requests, and occupied targets), BFS reachability, memoized acyclic move-DFS, and minimal-demand packing agree identically; $h_t(C+qe_t)=h_t(C)+q$ and $\lfloor|C|/\pi(G,t)\rfloor\le h_t(C)$ are checked on the tested graphs (occupancy test on $K_2\cart P_3$ covers root~$0$ at $q=2$ only, and the quotient check includes the positive-quotient stock $8e_5$ at target~$0$; the explicit unit/dichotomy assertions run on the first five graphs; capped interval checks are not run on $K_2\cart P_3$).}
\label{tab:verify-graphs}
\end{table}

In addition, \texttt{verify.py} confirms:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item \emph{Antichain and dichotomy checks:} every computed $\mathcal{M}_G(r)$ is a strict antichain containing $e_r$, with every $w\in\mathcal{M}_G(r)$ satisfying $w(r)\in\{0,1\}$ (and $w(r)=1\implies w=e_r$) and $|w|\le \pi(G,r)$.
  \item \emph{Contention witnesses:} $C=(0,2,0),\,D=(2,0,0)$ on $P_3$ and $C=(0,0,2),\,D=(2,0,0)$ on $K_3$ solve each single request independently while failing jointly.
  \item \emph{Stage-word frontier checks:} on both $P_2\cart P_2\cong C_4$ and $P_2\cart P_3$ (four test boards each), the product-stage BFS maximal outputs agree with combinations of per-fibre BFS maximal outputs (checked for necessary packability, without separately enumerating the reverse frontier of all packable outputs; the converse follows from Theorem~\ref{thm:word-equiv}) for every word in $\{\varepsilon,H,V,\HV,\VH,\HVH,\VHV\}$ ($28+28=56$ matches), plus the strict separation in Figure~\ref{fig:word-equiv}.
\end{itemize}

\section{Concluding remarks}\label{sec:conclusion}

The multi-target minimal-demand packing theorem (Theorem~\ref{thm:packing}) and the arbitrary-word stage equivalence (Theorem~\ref{thm:word-equiv}) provide an exact, self-contained algebraic interface between operational pebbling traces and finite integer packings. Because the Lean~4.37.1 development imposes no connectedness or acyclicity assumptions, it applies uniformly to arbitrary finite simple graphs, disconnected components, edgeless graphs, zero demands, repeated requests, and occupied targets.

Two natural directions remain open. First, while Theorem~\ref{thm:library} bounds the size of $\mathcal{M}_G(r)$ under a universal exact-mass threshold, the worst-case size of $\mathcal{M}_G(r)$ and the complexity of testing minimal-demand packability (given either $G$ directly or an explicit library $\mathcal{M}_G$) merit separate study. Second, extending Theorem~\ref{thm:word-equiv} from two-factor Cartesian products $G\cart H$ to $k$-factor products with words over $\{1,\dots,k\}^*$ is a straightforward inductive exercise, whereas deciding \emph{which} words suffice for a given product family remains a structural problem of the type pursued in Paper~N2~\cite{paperN2}.

\verification{Every theorem and lemma cited as Lean-verified in Table~\ref{tab:overview} is formalized end-to-end in a standalone Lean~4.37.1 package with Mathlib~v4.37.1 over \texttt{SimpleGraph} (entry point \texttt{PaperD2Audit}, five source modules: \texttt{Basic}, \texttt{Allocation}, \texttt{LibraryBounds}, \texttt{SinkBounds}, and \texttt{WordReachability}). Kernel replay with \texttt{leanchecker} passed with exit status~0; \texttt{\#print axioms} confirms that every audited theorem uses only the standard axioms \texttt{\{propext, Classical.choice, Quot.sound\}}, with zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}. The standalone verifier \texttt{package/verify.py} passed all concrete checks without optimization flags and properly rejected \texttt{python3 -O}.}

\begingroup\scriptsize\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}
\vspace{-6pt}
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}